\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage{graphicx}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,shapes.misc,calc}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={A gapped one-particle density matrix does not determine the topological phase},pdfauthor={Yan Ru Pei},pdfkeywords={one-particle density matrix, local topological markers, interacting topological phases, Chern insulators, class BDI, dephasing, purification}}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother

\newcommand{\CodeDOI}{10.5281/zenodo.24103301}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\mb}{\bar m}
\newcommand{\lc}{\lambda_c^2}
\newcommand{\dhat}{\hat d}
\newcommand{\zh}{\hat z}
\newcommand{\Ht}{\tilde h}
\newcommand{\T}{\mathcal T}
\newcommand{\Ok}{\mathcal O}
\newcommand{\rd}{\rho_{\rm d}}
\newcommand{\Hk}{H_{\rm Kit}}
\newenvironment{acknowledgments}{\section*{Acknowledgments}}{}

\title{A gapped one-particle density matrix does not determine the topological phase}
\author{Yan Ru Pei\\[0.3em]\small Independent researcher, USA\\[0.1em]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{November 2026}

\begin{document}
\maketitle

\begin{abstract}
Local topological markers computed from the band-flattened one-particle density matrix (OPDM) have been proposed as
diagnostics of interacting topological phases, with the statement that an open OPDM gap suffices; their authors noted
that a failure would need a gapped-OPDM state that cannot be joined to a Gaussian state without closing the gap, and
did not know such a state. We construct such states. One layer of commuting, on-site, charge-conserving gates, each
coupling an orbital to an ancilla pair holding one fermion, maps the OPDM $\rho$ of any state to
$\lambda^2\rho+(1-\lambda^2)\operatorname{diag}\rho$ on the original orbitals, with $\lambda$ the cosine of the gate
angle, at constant many-body spectrum and Hall conductance. At full dephasing, for an integer mean charge on every site,
the dressed state has the two-point functions of an on-site product state, so two gapped ground states with the same
gapped, on-site OPDM can have Hall conductances $e^2/h$ and $0$. For translation-invariant two-band insulators the
marker drops to zero at an exact threshold; certified witnesses in the Qi--Wu--Zhang model and, with the
time-reversal-symmetric version of the dressing, in the Kitaev chain have OPDM gaps above $0.33$ and $0.13$ and markers
$0$ inside nontrivial phases. The dressed Hamiltonians are free models rotated by an on-site unitary, strongly
interacting only in the bare-fermion basis; the bare-fermion OPDM is not covariant under such unitaries. Statements
restricted to weak interactions, or to states joined to a Gaussian state within their phase, are not contradicted.
\end{abstract}

\section{Introduction}\label{sec:intro}

Local topological markers express the invariant of a free-fermion insulator through its OPDM
\cite{BiancoResta2011,Hannukainen2022}. Hannukainen \emph{et al.}\ extended them to interacting states
\cite{HMBK2024}: when the OPDM spectrum has a gap at $1/2$, the OPDM can be flattened to a projector, and the markers of
the flattened matrix ``thus characterize the topology of the interacting phase'' (its abstract); the body extends the
classification to all states with a gapped OPDM spectrum (pp.~L032045-1 and -2). Ref.~\cite{Martinez2026} states the
same (Sec.~II, abstract), Ref.~\cite{HannukainenCooper2025} recalls it (Sec.~V), and Ref.~\cite{KleinKvorning2026}
restricts the extension to near-Gaussian states throughout.

Ref.~\cite{HMBK2024} also states its limits: its derivation covers states that can be adiabatically transformed into
a Gaussian state with the OPDM gap open, including ground states of weakly interacting Hamiltonians, but not some
states equivalent under non-Gaussian local unitaries, as in the reduction $\Z\to\Z_8$ \cite{FidkowskiKitaev2010}
(p.~L032045-2); and a failure would require a gapped-OPDM state that cannot be connected to a Gaussian state without
closing the gap, which the authors did not know how to construct (p.~L032045-4; arXiv v2, p.~4). We construct such
states. The region in which Ref.~\cite{HMBK2024} derives the markers survives: along a path of translation-invariant
states with open OPDM gap the flattened Chern number cannot change (Remark~\ref{rem:connect}). What fails is the
claim that the gap alone suffices.

Each orbital $j$ gets two ancilla orbitals on its site holding one fermion, and the gate $e^{-i\theta n_j\tau_j}$
rotates that fermion between them when $j$ is occupied. Scaling $\theta$ is a path at constant many-body spectrum, so
the dressed state stays in the phase and keeps its Hall conductance at every system size (Lemma~\ref{lem:hall}), while
the OPDM of every state transforms as
\begin{equation}\label{eq:map}
\rho\;\longmapsto\;\lambda^2\rho+(1-\lambda^2)\diag\rho,\qquad \lambda=\cos\theta
\end{equation}
(Lemma~\ref{lem:dressing}). At $\theta=\pi/2$, for an integer mean charge on every site, the dressed state and an
on-site product state have the same two-point functions on all modes (Theorem~\ref{thm:product}): one gapped, on-site
OPDM belongs both to a Chern insulator and to a product state, so no function of the OPDM gives the Hall conductance.
For translation-invariant two-band insulators the marker drops from the Chern number of the band to $0$ at
$\lc=|\mb|/(1+|\mb|)$, with $\mb$ the average orbital polarization (Theorem~\ref{thm:twoband}). Certified witnesses
follow for the Qi--Wu--Zhang (QWZ) model \cite{QWZ2006}, with OPDM gap in $[0.3322,0.3520]$ (Proposition~\ref{prop:qwz}),
and for the Kitaev chain, the noninteracting uniform limit of the chain on which Ref.~\cite{HMBK2024} demonstrates its
markers, with Nambu OPDM gap in $[0.1324,0.1332]$ (Theorem~\ref{thm:bdi}, Fig.~\ref{fig:switch}). Unlike the $\Z_8$
example, where the marker separates states of one interacting phase but stays correct modulo $8$, here it assigns $0$
to a state with Hall conductance $e^2/h$ in class A, where interactions do not reduce the classification, and to a
state with nonzero $\Z_8$ index in class BDI.

The witnesses are strongly interacting only in the bare-fermion basis. $H_\theta$ is a free Hamiltonian conjugated by
a depth-one on-site unitary $U_\theta$: in Eq.~\eqref{eq:Htheta} a hopping $t_{ij}$ becomes $\lambda^2t_{ij}$ plus
ancilla-assisted hopping of amplitudes $\lambda\sin\theta\,t_{ij}$ and $\sin^2\theta\,t_{ij}$, and the marker fails only
above $\theta_c=\arccos\lambda_c$, which exceeds $0.95$\,rad (QWZ) and $1.09$\,rad (chain). For the dressed fermions
$U_\theta c_jU_\theta^\dagger$ the OPDM is the undressed one and the marker is correct. The bare-fermion OPDM is not
covariant under non-Gaussian on-site unitaries, and nothing in the OPDM identifies the local basis in which a state is
near Gaussian. Appendix~\ref{app:further} adds a bound for states whose occupations stay away from $1/2$, with
vanishing markers for translation-invariant ones (Theorem~\ref{thm:bound}); a nonzero marker in a trivial phase, known in class BDI from eight Fidkowski--Kitaev chains
\cite{FidkowskiKitaev2010} and new in class A; a transition the marker does not see; and OPDM gaps arbitrarily close
to $1$ with a closing many-body gap, so no OPDM-gap threshold below $1$ holds uniformly (Corollary~\ref{cor:both}).

\emph{Relation to earlier work.} Kiely and Xu \cite{KielyXu2025} found the index transition for mixed states: under
site-density dephasing the flattened correlation matrix of a Chern insulator changes its Chern number at finite
dephasing, a threshold that Theorem~\ref{thm:twoband} makes explicit for per-orbital dephasing
(Appendix~\ref{app:numerics}). They describe dephasing as a coupling to ancilla qubits through Kraus operators (p.~1),
and attribute the flat-band Hamiltonian to Ref.~\cite{TZV2010}, citing Ref.~\cite{HMBK2024} among its uses (p.~2).
Huang \emph{et al.}\ \cite{Huang2026} note that an arbitrary purification cannot see mixed-state transitions, since
local channels have local-unitary Stinespring dilations, and find a quantized spin-Hall response in a canonical
purification of a dephased Chern insulator; Ref.~\cite{Reddy2026} treats the Kane--Mele $\Z_2$ index. Combining these
already gives pure states in the Chern phase whose system correlation matrix has trivial flattened Chern number;
Lemma~\ref{lem:hall} makes this exact. New here are the product-state twin with identical two-point functions on all
modes (Theorem~\ref{thm:product}), the full OPDM including the ancillas (Theorem~\ref{thm:twoband}(1)), the
time-reversal-symmetric version with the marker of Ref.~\cite{HMBK2024} (Theorem~\ref{thm:bdi}), and certified
witnesses. Appendix~\ref{app:numerics} relates the result to entanglement spectra
\cite{LiHaldane2008,Pollmann2010,Peschel2003,Fidkowski2010}, to zero-frequency Green's functions
\cite{WangZhang2012,Gurarie2011,You2014}, the subject of the companion paper \cite{PeiII}, and to
Refs.~\cite{Zheng2020,Watanabe2026}.

\section{Setting}\label{sec:setting}

The lattice is a torus $\Z_L^D$ or $\Z^D$ with orbitals $j=(x,a)$, $x$ a site and $a=1,\dots,n$, fermions $c_j$ and
$n_j=c_j^\dagger c_j$; each orbital has two ancilla orbitals $b_{j,1},b_{j,2}$ on its site. Over all modes $a_p$,
$\rho_{pq}=\langle a_q^\dagger a_p\rangle$ and $\kappa_{pq}=\langle a_pa_q\rangle$, so a Slater determinant with
projector $P$ has $\rho=P$; Ref.~\cite{HMBK2024} uses $\tilde\varrho=\rho^T$ and the Nambu matrix
$\varrho=\bigl(\begin{smallmatrix}\tilde\varrho&\kappa\\\kappa^\dagger&1-\tilde\varrho^*\end{smallmatrix}\bigr)$ (its
Eq.~(1)), which changes every Chern marker by the same sign. $\Pi[\rho]$ is the spectral projector of $\rho$ on
$(1/2,1]$, and the OPDM gap $\Delta[\rho]$ is the smallest eigenvalue above $1/2$ minus the largest below. The markers
are $C(r)=-4\pi\operatorname{Im}\sum_\alpha\langle r\alpha|\Pi X(1-\Pi)Y\Pi|r\alpha\rangle$ \cite{BiancoResta2011},
which for translation-invariant $\Pi=\Pi[\rho]$ on $\Z^2$ is the Chern number $C[\Pi]$ up to a convention sign, and
in one dimension $\nu(r)=-2\sum_\alpha[\Pi SX\Pi]_{(r\alpha),(r\alpha)}$ for a local involution $S$ with
$S\Pi S=1-\Pi$ (Eq.~(2) of Ref.~\cite{HMBK2024}). States are in the same phase if joined by a symmetric gapped path or
by a finite-depth circuit of symmetric gates $e^{-i\theta K}$ \cite{ChenGuWen2010,HastingsWen2005,Bachmann2012}, $K$
Hermitian, parity-even, commuting with the charge and odd under complex conjugation $\T$ (class BDI), so that
$\theta\to t\theta$ is a symmetric path at constant spectrum. The Hall conductance is $C_{\rm mb}e^2/h$, with
$C_{\rm mb}$ the many-body Chern number of the twisted family \cite{NTW1985}.

\emph{The gate.} Let $A_0=\prod_jb_{j,1}^\dagger|0\rangle$, the ground state of $H_A=\sum_jw_j$ with
$w_j=b_{j,2}^\dagger b_{j,2}-b_{j,1}^\dagger b_{j,1}$; let $\tau_j$ be the real hop $h_j=b_{j,1}^\dagger
b_{j,2}+\mathrm{h.c.}$ or the imaginary hop $\Ht_j=i(b_{j,1}^\dagger b_{j,2}-\mathrm{h.c.})$; and
\begin{equation}\label{eq:gate}
U_\theta=\prod_je^{-i\theta_jK_j},\quad K_j=n_j\tau_j,\qquad \lambda_j=\cos\theta_j,\qquad
\Psi_\theta=U_\theta(\Psi\otimes A_0),\qquad H_\theta=U_\theta(H+H_A)U_\theta^\dagger .
\end{equation}
Since $e^{-i\theta_jK_j}=(1-n_j)+n_je^{-i\theta_j\tau_j}$, the ancilla fermion is rotated from $b_{j,1}$ towards
$b_{j,2}$ when $j$ is occupied; traced over the ancillas, this is phase damping that multiplies each coherence between
$n_j=0$ and $1$ by $\lambda_j$. For $H=\sum_{i\ne j}t_{ij}c_i^\dagger c_j+\sum_j\varepsilon_jn_j+V(\{n_j\})$,
\begin{equation}\label{eq:Htheta}
H_\theta=\sum_{i\ne j}t_{ij}c_i^\dagger c_j\,e^{-i\theta_i\tau_i}e^{i\theta_j\tau_j}+\sum_j\varepsilon_jn_j+V(\{n_j\})
+\sum_j\bigl[(1-n_j)w_j+n_je^{-i\theta_j\tau_j}w_je^{i\theta_j\tau_j}\bigr];
\end{equation}
on the sector where every pair holds one fermion, which contains the ground state, the hopping factor for uniform
$\theta$ is $\lambda^2+i\lambda\sin\theta\,(\tau_j-\tau_i)+\sin^2\theta\,\tau_i\tau_j$. The $K_j$ commute with
each other, with every $n_i$ and with every pair number $N_{A,i}$; with the imaginary hop they are odd under $\T$
(Appendix~\ref{app:lemmas}).

\section{Results}\label{sec:results}

\begin{lemma}[Dressing formula]\label{lem:dressing}
For every state $\Psi$ of the system (no Gaussianity or symmetry assumed) and $i\ne j$,
$\langle c_i^\dagger c_j\rangle_\theta=\lambda_i\lambda_j\langle c_i^\dagger c_j\rangle$,
$\langle c_ic_j\rangle_\theta=\lambda_i\lambda_j\langle c_ic_j\rangle$ and $\langle n_j\rangle_\theta=\langle
n_j\rangle$, where $\langle\cdot\rangle_\theta$ is the expectation in $\Psi_\theta$. With $n=\langle n_j\rangle$ and
$s_j=\sin\theta_j$, the pair of $j$ has $\langle b_{j,1}^\dagger b_{j,1}\rangle_\theta=1-ns_j^2$,
$\langle b_{j,2}^\dagger b_{j,2}\rangle_\theta=ns_j^2$, and $\langle b_{j,1}^\dagger b_{j,2}\rangle_\theta=-in\lambda_js_j$
(real hop) or $-n\lambda_js_j$ (imaginary hop), with eigenvalues $\frac12(1\pm\sqrt{1-4n(1-n)s_j^2})$. All other
normal and anomalous two-point functions vanish. For uniform $\theta$ the system block is
$\lambda^2\rho+(1-\lambda^2)\diag\rho$, and likewise for the Nambu matrix.
\end{lemma}

\begin{lemma}[Constant spectrum and Hall response]\label{lem:hall}
Let $H$ be a finite-range, charge-conserving Hamiltonian on $\Z_L^2$ whose twisted family has a nondegenerate ground
state at every twist, with ground state $\Psi$. For every $\theta$, $H_\theta$ is finite-range and charge-conserving,
has the spectrum of $H+H_A$ and the unique ground state $\Psi_\theta$, and $t\mapsto H_{t\theta}$ keeps the spectrum,
so $\Psi_\theta$ is in the phase of $\Psi\otimes A_0$. The twisted family of $H_\theta$ is
$U_\theta(H(\varphi)+H_A)U_\theta^\dagger$, so the many-body Chern number and the Kubo Hall conductance of $H_\theta$
are those of $H$ at every $L$, whether or not the ancillas carry charge; for free fermions with gapped bands they equal
the sum of the Chern numbers of the filled bands.
\end{lemma}

Appendix~\ref{app:lemmas} gives the proofs and the infinite-volume version \cite{KapustinSopenko2020}.

\begin{figure}[t]
\centering
\includegraphics[width=0.94\textwidth]{figures/fig1.pdf}
\caption{The marker switches off at fixed phase. (a) QWZ, $M=1$; (b) Kitaev chain, $t_o=1/2$, $t_e=1$; $\lambda^2=1$ is
undressed. Solid: OPDM gap of the infinite system, $|\lambda^2-(1-\lambda^2)|\mb||$ ($\mb\to\bar z$ in (b)). Thick
grey: marker of the infinite system (Theorems~\ref{thm:twoband}, \ref{thm:bdi}). Circles: (a) FHS number on the
$24\times24$ torus; (b) Eq.~(2) of Ref.~\cite{HMBK2024} on a ring of $120$ sites, all modes, averaged over $20$ sites;
its value $0.11$ at $\lambda^2=0.2$ is a finite-size effect where the OPDM gap is $0.0069$. Dashed: the phase invariant
(Lemma~\ref{lem:hall}): (a) Hall conductance in units of $e^2/h$, (b) marker of the undressed chain. Floating point.}
\label{fig:switch}
\end{figure}

\begin{theorem}[Same gapped OPDM, different Hall conductances]\label{thm:product}
Let $\Psi$ have orbital occupations $n_{x,a}$ with $\sum_an_{x,a}=m_x\in\Z$ on every site $x$, and let
$\theta_j=\pi/2$ for all $j$. For each $x$ choose a probability distribution $p_x$ on the $m_x$-element subsets
$\Ok\subseteq\{1,\dots,n\}$ with marginals $\sum_{\Ok\ni a}p_x(\Ok)=n_{x,a}$ (one exists), and set
\begin{equation}\label{eq:Xi}
\Xi=\bigotimes_x\chi_x,\qquad
\chi_x=\sum_{\Ok}\sqrt{p_x(\Ok)}\,\prod_{a\in\Ok}c_{x,a}^\dagger b_{(x,a),2}^\dagger\prod_{a\notin\Ok}b_{(x,a),1}^\dagger|0\rangle .
\end{equation}
(a) $\Psi_\theta$ and $\Xi$ have the same normal and anomalous two-point functions on all modes. Their common OPDM is
diagonal, with entries $n_j$ on $c_j$ and $1-n_j$, $n_j$ on $b_{j,1}$, $b_{j,2}$, and gap $\Delta=\min_j|2n_j-1|$.
(b) Its flattened projector commutes with every position operator, so the Chern marker and the chiral marker (for every
on-site $S$ with $S\Pi S=1-\Pi$) vanish identically, on any lattice and with any boundary conditions. (c) If in
addition $\Psi$ is the unique gapped ground state of a finite-range charge-conserving $H$ with Hall conductance
$\sigma$, then $\Psi_\theta$ is the unique gapped ground state of the finite-range charge-conserving $H_\theta$, in the
phase of $\Psi\otimes A_0$, with Hall conductance $\sigma$, while $\Xi$ is the unique gapped ground state of an on-site
charge-conserving Hamiltonian, with Hall conductance $0$.
\end{theorem}

Each component of $\chi_x$ carries $\Ok$ twice, as configuration and as ancilla record (Appendix~\ref{app:proofs}).
For QWZ at $M=1$, (c) holds with $\sigma=\pm e^2/h$ and $\Delta=\mb\in[0.4802,0.5023]$.

\begin{theorem}[Two bands: exact threshold]\label{thm:twoband}
Let $d:T^D\to\R^3\setminus\{0\}$ be continuous, $\dhat=d/|d|$, $P(k)=\frac12(1-\dhat(k)\cdot\sigma)$, and $\Psi$ the
Slater determinant filling $P$ (on a torus, Brillouin-zone averages become averages over the allowed momenta). Let
$\mb=\langle\dhat_z\rangle_{\rm BZ}$, $\theta$ uniform, $\lambda^2=\cos^2\theta$,
\begin{equation}\label{eq:g}
g(k)=\lambda^2\dhat(k)+(1-\lambda^2)\mb\,\zh,\qquad r=\sqrt{\lambda^2+(1-\lambda^2)\mb^2}.
\end{equation}
(1) The OPDM of $\Psi_\theta$ is block diagonal in $k$, with system block $\frac12(1-g(k)\cdot\sigma)$ and four
$k$-independent ancilla eigenvalues $\frac12(1\pm r)$, $r\ge\max_k|g(k)|$. (2) $\Delta=\min_k|g(k)|\ge
|\lambda^2-(1-\lambda^2)|\mb||$, with equality if and only if $\dhat$ attains $-\sgn(\mb)\zh$ or $\mb\lambda=0$. If
$\mb\ne0$, the gap closes if and only if $\lambda^2=\lc:=|\mb|/(1+|\mb|)$ and $\dhat(k^*)=-\sgn(\mb)\zh$ for some $k^*$;
if $\mb=0$, $\Delta=\lambda^2$. (3) For $D=2$, $C[\Pi[\rho_\theta]]=C[P]$ for $\lambda^2>\lc$ and $0$ for
$\lambda^2<\lc$; the ancillas contribute $0$. If $C[P]\ne0$, then $\Delta=(1+|\mb|)|\lambda^2-\lc|$. (4) For $D=1$,
if $\dhat$ lies in a plane containing $\zh$, the winding of $\hat g=g/|g|$ in that plane is that of $\dhat$ for
$\lambda^2>\lc$ and $0$ for $\lambda^2<\lc$.
\end{theorem}

Above $\lc$, $\hat g$ is homotopic to $\dhat$; below, $\hat g$ misses a pole. For real-analytic $d$, $\Pi[\rho_\theta]$
decays exponentially when $\Delta>0$ (Appendix~\ref{app:proofs}).

\begin{proposition}[Certified QWZ witness]\label{prop:qwz}
For $d=(\sin k_x,\sin k_y,1+\cos k_x+\cos k_y)$ (QWZ at $M=1$), half filling, real hop, uniform $\theta$: (1)
$|C[P]|=1$, and the many-body Chern number of $H_\theta$ is $C[P]$ for every $\theta$ and every $L\ge2$. (2)
$\mb\in[0.4802,0.5023]$, so $\lc\in[0.3244,0.3344]$ and $\theta_c>0.95$\,rad. The marker is $0$ at $\lambda^2=1/10$,
$1/5$, $3/10$, $8/25$ and $C[P]$ at $\lambda^2=17/50$, $1/2$. At $\lambda^2=1/10$ ($\theta=1.249$\,rad) the OPDM gap is
$\frac9{10}\mb-\frac1{10}\in[0.3322,0.3520]$. (3) On the $24\times24$ and $25\times25$ tori the Fukui--Hatsugai--Suzuki
number \cite{FHS2005} of $\Pi[\rho_\theta]$ is $1$ at $\lambda^2\in\{1,\frac12,\frac{17}{50}\}$ and $0$ at
$\lambda^2\in\{\frac8{25},\frac1{10},0\}$. Items (2) and (3) are certified in interval arithmetic
(Appendix~\ref{app:numerics}).
\end{proposition}

\begin{theorem}[The chain and marker of Ref.~\cite{HMBK2024}]\label{thm:bdi}
Let $\Hk=\sum_j[t_o(2n_j-1)-t_e(c_j^\dagger c_{j+1}+\mathrm{h.c.})+t_e(c_jc_{j+1}+\mathrm{h.c.})]$, Eq.~(3) of
Ref.~\cite{HMBK2024} without its four-fermion term and with $t_{2j-1}=t_o$, $t_{2j}=t_e$ (the Kitaev chain
\cite{Kitaev2001}), with ground state $\Psi_{\rm Kit}$; use the imaginary hop and uniform $\theta$. (1) $U_\theta$ is a
symmetric dressing for class BDI, and $H_\theta$ is $\T$- and parity-symmetric with the spectrum of $\Hk+H_A$ on closed
and open chains; its Majorana end operators are $U_\theta\gamma U_\theta^\dagger$, localized where those of $\Hk$ are.
(2) Let $0<|t_o|<|t_e|$ and $\bar z=1-2\langle n_j\rangle$, which has the sign of $t_o$. The chiral marker of
$\Psi_\theta$ is $\nu_0$ for $\lambda^2>\lc$ and $0$ for $\lambda^2<\lc$, where $\lc=|\bar z|/(1+|\bar z|)$ and
$\nu_0=\pm1$ is the marker of $\Psi_{\rm Kit}$; the Nambu OPDM gap is $|\lambda^2-(1-\lambda^2)|\bar z||$ and closes
only at $\lc$, at $k=0$ or $\pi$. (3) For $t_o=1/2$, $t_e=1$: $\bar z\in[0.25823,0.25908]$, $\lc\in[0.20523,0.20577]$,
$\theta_c>1.09$\,rad; at $\lambda^2=1/10$ the marker is $0$ and the gap lies in $[0.1324,0.1332]$; and $\nu_0=+1$ in
the conventions of Ref.~\cite{HMBK2024} (floating point). (4) For $|t_o|>|t_e|$ the gap never closes and the marker is
$0$ for all $\theta$.
\end{theorem}

The witness keeps the $\Z_8$ index \cite{FidkowskiKitaev2011,TurnerPollmannBerg2011} of $\Psi_{\rm Kit}\otimes A_0$
(proof in Appendix~\ref{app:bdi}).

\section{Discussion}\label{sec:discussion}

\begin{remark}[Connection to a Gaussian state]\label{rem:connect}
Let $\rho_\theta$ be the OPDM of the witness of Proposition~\ref{prop:qwz} at $\lambda^2=1/10$. Along a norm-continuous
family of gapped, translation-invariant, uniformly local OPDMs the Chern number of the flattened matrix is constant, so
no such family joins $\rho_\theta$ (marker $0$) to the OPDM of $\Psi\otimes A_0$, a Gaussian state of its phase. Among
translation-invariant connections the witness is therefore the kind of state the p.~L032045-4 sentence of
Ref.~\cite{HMBK2024} asks for (Ref.~\cite{Kitaev2006} could remove the restriction).
\end{remark}

Read literally, with any connection of OPDMs allowed, that sentence does not describe the witness either
(Remark~\ref{rem:literal}). The failure is not fine-tuned under small translation-invariant perturbations
(Remark~\ref{rem:stable}, a sketch); the random-circuit ``generic states'' and many-body localized states of
Ref.~\cite{HMBK2024} are not addressed. As $\lambda^2$ acts like a quasiparticle weight, the threshold
$Z_c=|\mb|/(1+|\mb|)$ echoes the quasiparticle condition of Ref.~\cite{Zheng2020}.

\emph{Extra orbitals and limits.} No stacking equivalence is used: $H+H_A$ is a free model with the invariant of $H$,
joined to $H_\theta$ at constant spectrum. Witnesses without extra orbitals \cite{PeiII}, the Chern--Simons marker and
class AIII are not treated; a phase label from the state needs more than the bare-fermion OPDM, e.g.\ the conductance
of Ref.~\cite{KapustinSopenko2020} or the $\Z_8$ index \cite{FidkowskiKitaev2011,TurnerPollmannBerg2011}.

\begin{acknowledgments}
This research received no external funding.
\end{acknowledgments}

The author declares no competing interests.

\section*{Data availability}
The code and data that support the findings of this article are openly available~\cite{PeiCode}.

\appendix

\section{The gates and Lemmas~\ref{lem:dressing} and~\ref{lem:hall}}\label{app:lemmas}

\paragraph{The gates (Sec.~\ref{sec:setting}).} $n_j$ and $\tau_j$ are Hermitian, even and act on disjoint modes, so they
commute and $K_j$ is Hermitian and even. Even operators on disjoint mode sets commute, and $n_i$ commutes with $n_j$,
so $[K_i,K_j]=0$. A hop conserves the particle number $N_{A,j}=b_{j,1}^\dagger b_{j,1}+b_{j,2}^\dagger b_{j,2}$ of its pair, so $\tau_j$
commutes with $N_{A,j}$ and with every
number operator, and so does $K_j$. In the occupation basis $\Ht_j$ is $i$ times a real antisymmetric matrix and $n_j$
is real and diagonal, so $K_j$ is imaginary and $e^{-i\theta K_j}$ is real. On the one-particle sector of a pair
$\tau_j^2=1$, so there $e^{\mp i\theta\tau_j}=\cos\theta\mp i\sin\theta\,\tau_j$, which gives the hopping factor
after Eq.~\eqref{eq:Htheta}.

\paragraph{Lemma~\ref{lem:dressing}.} \emph{Step 1.} For $i\ne j$, $U_i$ is even on modes disjoint from $c_j$ and
commutes with it. Since $c_jn_j=c_j$, $n_jc_j=0$ and $[\tau_j,c_j]=0$, we have $c_jK_j^m=c_j\tau_j^m$ and
$K_j^mc_j=0$ for $m\ge1$, so $c_jU_j=c_je^{-i\theta_j\tau_j}$, $U_j^\dagger c_j=c_j$, and
$U_\theta^\dagger c_jU_\theta=c_je^{-i\theta_j\tau_j}$. \emph{Step 2.} For $i\ne j$,
$\langle c_i^\dagger c_j\rangle_\theta=\langle\Psi\otimes A_0|c_i^\dagger c_j\,e^{i\theta_i\tau_i}e^{-i\theta_j\tau_j}|\Psi\otimes A_0\rangle
=\langle c_i^\dagger c_j\rangle\,\langle e^{i\theta_i\tau_i}\rangle_{A_0}\langle e^{-i\theta_j\tau_j}\rangle_{A_0}$,
because $A_0$ is an even product state over the pairs and the ancilla operators are even. With
$e^{\mp i\theta\tau}=\cos\theta\mp i\sin\theta\,\tau$ on the one-particle sector and $\langle\tau\rangle=0$ in
$b_1^\dagger|0\rangle$ this gives $\lambda_i\lambda_j$. The same computation applies to $c_ic_j$, and $U_\theta$
commutes with $n_j$. \emph{Step 3.} For an even operator $X$ of pair $j$,
$U_\theta^\dagger XU_\theta=(1-n_j)X+n_je^{i\theta_j\tau_j}Xe^{-i\theta_j\tau_j}$, so
$\langle X\rangle_\theta=(1-n)\langle a|X|a\rangle+n\langle\phi|X|\phi\rangle$ with $a=b_{j,1}^\dagger|0\rangle$ and
$\phi=e^{-i\theta_j\tau_j}a$; here $h|10\rangle=|01\rangle$ and $\Ht|10\rangle=-i|01\rangle$ in the occupations of
$(b_{j,1},b_{j,2})$. Evaluating on $b_\alpha^\dagger b_\beta$ gives the stated block, of trace $1$ and determinant
$n(1-n)s_j^2$. \emph{Step 4.} $U_\theta$ commutes with every $N_{A,i}$, and $\Psi\otimes A_0$ has $N_{A,i}=1$, so
$\Psi_\theta$ has too. Every bilinear that changes some $N_{A,i}$ ($c_j^\dagger b_{i,\alpha}$, $b_{i,\alpha}^\dagger
b_{k,\beta}$ with $i\ne k$, and all anomalous ones involving an ancilla) has zero expectation. The Nambu form follows
because $\kappa_{jj}=0$ for every mode. \qed

\paragraph{Lemma~\ref{lem:hall}.} Conjugation by a unitary preserves the spectrum; $U_\theta h_ZU_\theta^\dagger$ is
supported on $Z$ and its ancilla orbitals because $U_\theta$ is a product of on-site factors; charge conservation is
shown above; and $H+H_A$ has the unique ground state $\Psi\otimes A_0$. The path $t\mapsto H_{t\theta}$ consists of
such Hamiltonians, each with the spectrum of $H+H_A$. A twisted term is $h_Z(\varphi)=Gh_ZG^\dagger$ with $G$ a
function of on-site charges, either of the system orbitals alone or of all orbitals. $U_\theta$ commutes with every
such $G$, so $U_\theta h_Z(\varphi)U_\theta^\dagger=G(U_\theta h_ZU_\theta^\dagger)G^\dagger$, and $H_A$ is on-site and
untwisted. The ground-state projector of the twisted family of $H_\theta$ is therefore
$U_\theta(P(\varphi)\otimes|A_0\rangle\langle A_0|)U_\theta^\dagger$, with a $\varphi$-independent unitary and a
$\varphi$-independent rank-one factor, so its Berry curvature on the flux torus is that of $P(\varphi)$. The Kubo
formula is a spectral expression in $H(\varphi)$ and $\partial_\varphi H(\varphi)$, both conjugated by $U_\theta$.
For free fermions, at twist $\varphi$ the ground state is the Slater determinant of the filled Bloch states at momenta
$k_n+\varphi/L$; its Berry curvature is $L^{-2}\sum_n\tr F(k_n+\varphi/L)$, and integration over
$\varphi\in[0,2\pi)^2$ tiles the Brillouin zone once. \qed

\paragraph{Infinite volume.} On $\Z^2$, if $\Psi$ is the unique gapped ground state of a charge-conserving Hamiltonian
with exponentially decaying interactions, the Kapustin--Sopenko conductance of $\Psi_\theta$ equals that of $\Psi$.
Take the ancillas neutral, so the charge is $Q=\sum_xQ_x$ with $Q_x=\sum_an_{(x,a)}$. $U_\theta$ is the automorphism
generated by the on-site, charge-conserving 0-chain $F_j=\theta_jn_j\tau_j$, so by Ref.~\cite{KapustinSopenko2020}
(Sec.~4.1, the invariance under $U(1)$-invariant locally generated automorphisms) the conductance of $\Psi_\theta$
equals that of $\Psi\otimes A_0$. For the latter, the conductance is $2\langle\mathcal M_{ABC}\rangle$ built from a
current $\mathcal K$ with $\langle(Q-\partial\mathcal K)_j\cdots\rangle=0$ (their Eqs.~(21), (43)--(49)), and any such
$\mathcal K$ gives the same value. If $\mathcal K$ is a current for $\Psi$, then $\mathcal K\otimes1$ is one for
$\Psi\otimes A_0$: with neutral ancillas $Q_j-(\partial(\mathcal K\otimes1))_j=\tilde Q_j\otimes1$, and expectations in
$\Psi\otimes A_0$ of products $(\tilde Q_j\otimes1)(A\otimes B)$ factorize, so it does not excite the product state
because $\tilde Q_j$ does not excite $\Psi$. The resulting $\mathcal M_{jkl}$ is $\mathcal M^\Psi_{jkl}\otimes1$, whose
expectation in $\Psi\otimes A_0$ is that in $\Psi$. If the ancillas are charged, $Q_x$ gains $\sum_{j\in x}N_{A,j}$,
which commutes with all these operators and has $A_0$ as an eigenstate, so the conclusion is unchanged. \qed

\section{Further results}\label{app:further}

\begin{theorem}[Trivial flattened OPDM at strong dephasing]\label{thm:bound}
Let the OPDM (or Nambu matrix) $\rho$ of a state have diagonal entries with $|n_j-\frac12|\ge\delta>0$, let
$\rd=\diag\rho$ (the Nambu diagonal in the Nambu case), and let $\lambda^2<2\delta/(1+2\delta)$. Then the dressed matrix
has $\Delta\ge2\eta$, $\eta=(1-\lambda^2)\delta-\lambda^2/2$, and the system block is joined to a diagonal matrix by
$t\mapsto(1-\lambda^2)(\rd-\frac12)+t\lambda^2(\rho-\frac12)$, $t\in[0,1]$, with gap at least $2\eta$. For
translation-invariant states all Chern numbers of $\Pi[\rho_\theta]$ vanish, and so does the winding when $\rho$ and
$\rd$ satisfy a chiral constraint. For two bands the bound is $\lc$, so it is sharp.
\end{theorem}

\begin{corollary}[Both directions, no uniform threshold]\label{cor:both}
(1) Stack QWZ (Chern number $C\ne0$) with its mirror image $d_y\to-d_y$ and fully dephase the first layer only, with
ancilla pairs on its two orbitals. With $\mu$ the layer Pauli matrices, the stack is joined to a product state by the
gapped path $\cos t\,(d_x\sigma_x+d_y\sigma_y\mu_z+d_z\sigma_z)+\sin t\,\sigma_y\mu_x$, so its Hall conductance is $0$,
while the dressed state has OPDM gap $|\mb|$ and Chern marker $-C$. (2) At $\theta=\pi/2$, $M\in[1,3]$, the OPDMs of
the dressed QWZ states $\Psi_\theta(M)$ are on-site with gap $\mb(M)\ge0.48$ and marker $0$, while the Hall
conductance jumps at $M=2$, where $H_\theta(M)$ closes its gap. (3) For every $\varepsilon>0$ there is a gapped ground
state with nonzero Hall conductance whose OPDM is on-site, within $\varepsilon$ of a projector, and has marker $0$: take
$d=(a\sin k_x,a\sin k_y,M+\cos k_x+\cos k_y)$, $\theta=\pi/2$, $a\to0$ and then $M\to2^-$. Along this family the
many-body gap of $H_\theta$, at most $2\min_k|d|$, tends to $0$; at $a=0.05$, $M=1.95$ the occupations are about $0.009$
and $0.991$ and $2\min_k|d|\approx0.031$, against a bandwidth $2\max_k|d|=7.9$.
\end{corollary}

In (1) the eight-chain stack of Ref.~\cite{FidkowskiKitaev2010} is the class-BDI precedent: a Gaussian state with chiral
marker $8$ in the trivial interacting phase; item (1) gives the effect in class A, where interactions do not reduce the
classification. In (3) the natural orbitals are the on-site modes, so the state is locally close to the product Slater
determinant that fills the modes with occupation above $1/2$: on a region with $k$ modes the fidelity of the reduced
states is at least $1-k\varepsilon$, by a union bound over the occupations. What the occupation spectrum does not
certify is that this nearby Gaussian state lies in the phase of the witness. The undressed state in this limit already
has occupations near $0$ and $1$, so item (3) is as much about near-critical Chern insulators as about the dressing.

\begin{remark}[The literal reading]\label{rem:literal}
Lowering $\lambda^2$ from $1/10$ to $0$ at $M=1$, raising $M$ from $1$ to $3$ at $\lambda=0$, and raising $\lambda^2$
to $1$ at $M=3$ is a norm-continuous family of OPDMs of dressed QWZ states with gap at least $0.33$, from the witness
of Proposition~\ref{prop:qwz} to the trivial Gaussian state at $M=3$ (times $A_0$). It crosses the critical point
$M=2$ of the Hamiltonian, so it is not adiabatic in the usual sense, and we draw from it no conclusion about the region
of p.~L032045-2 of Ref.~\cite{HMBK2024}.
\end{remark}

\begin{remark}[Stability, a sketch]\label{rem:stable}
Consider perturbations $H_\theta+\epsilon V$ with $V$ finite-range, symmetric and translation-invariant, and $\epsilon$
small compared with the many-body gap of $H_\theta$ in interaction norm. By quasi-adiabatic continuation
\cite{HastingsWen2005,Bachmann2012} the perturbed ground state is the image of $\Psi_\theta$ under a locally generated
automorphism, so it stays in the phase and keeps its Hall conductance \cite{KapustinSopenko2020}; with Lieb--Robinson
bounds its two-point functions change by an amount that tends to $0$ with $\epsilon$ and decays summably in distance,
so $\rho_\theta(k)$ moves continuously and uniformly in $k$, and the marker stays $0$ while the motion is below half the
OPDM gap. We have not quantified the constants.
\end{remark}

\paragraph{Proofs.} \emph{Theorem~\ref{thm:bound}.} $0\le\rho\le1$ gives $\|\rho-\frac12\|\le\frac12$, and
$(1-\lambda^2)(\rd-\frac12)$ is diagonal with entries of modulus at least $(1-\lambda^2)\delta$. By Weyl's inequality the
eigenvalues of $(1-\lambda^2)(\rd-\frac12)+t\lambda^2(\rho-\frac12)$, $t\in[0,1]$, stay outside $(-\eta,\eta)$. In the
translation-invariant case the same holds at each $k$, uniformly, so the flattened projectors along the path are
continuous on $[0,1]\times T^D$ and $\Pi[\rho_\theta]$ is homotopic to a constant projector; a chiral constraint
respected by $\rho$ and $\rd$ is respected along the path. Ancilla blocks: $\sqrt{1-4n(1-n)s^2}\ge|2n-1|\ge2\delta$. The
Nambu diagonal satisfies the particle--hole constraint. For two bands $\delta=|\mb|/2$ and $2\delta/(1+2\delta)=\lc$.
\emph{Corollary~\ref{cor:both}.} (1) $\sigma_y\mu_x$ anticommutes with $\sigma_x$, $\sigma_y\mu_z$ and $\sigma_z$, so
the path squares to $\cos^2t\,|d|^2+\sin^2t>0$; at $t=\pi/2$ it is on-site. The dressed OPDM is $\diag(n_A,n_B)\oplus
P_2\oplus$ (on-site ancilla blocks), with $P_2$ the projector of the second layer, $C[P_2]=-C$. (2)
$\partial_M\dhat_z=(d_x^2+d_y^2)/|d|^3\ge0$, so $\mb(M)$ is nondecreasing, and $\mb(1)\ge0.4802$
(Proposition~\ref{prop:qwz}); then Theorem~\ref{thm:product} and Lemma~\ref{lem:hall}, with the QWZ Chern number $C[P]$
for $0<M<2$ and $0$ for $M>2$. (3) As $a\to0$, $\dhat_z\to\sgn(M+\cos k_x+\cos k_y)$ almost everywhere, so by dominated
convergence $\mb$ tends to $1-2|\{k:\cos k_x+\cos k_y<-M\}|/(4\pi^2)$, which tends to $1$ as $M\to2^-$; the Chern
number is constant in $a>0$ because $d\ne0$. The distance of the OPDM from a projector is $(1-\mb)/2$. The QWZ
particle--hole excitations of energy $2\min_k|d|$ are in the spectrum of $H+H_A$, hence of $H_\theta$, and $\min_k|d|\le
|d(\pi,\pi)|=2-M$. The fidelity bound: the probability that the occupations of $k$ on-site modes all agree with the
product state is at least $1-\sum\min(n,1-n)\ge1-k\varepsilon$. \emph{Remark~\ref{rem:literal}.} First leg:
$\Delta=(1-\lambda^2)\mb-\lambda^2$ increases as $\lambda^2$ decreases to $0$. Second leg: Corollary~\ref{cor:both}(2);
the diagonal entries $\frac12(1\mp\mb(M))$ are continuous in $M$. Third leg: at $M=3$, $d_z\ge1$ and
$d_x^2+d_y^2\le2$, so $\dhat_z\ge1/\sqrt3$, $\mb(3)\ge1/\sqrt3$ and $g_z\ge1/\sqrt3$. The ancilla blocks are gapped by at
least the same amounts (Theorem~\ref{thm:twoband}(1)). \qed

\section{Proofs of Theorems~\ref{thm:product} and~\ref{thm:twoband} and Remark~\ref{rem:connect}}\label{app:proofs}

\paragraph{Theorem~\ref{thm:product}.} At $\lambda_j=0$ Lemma~\ref{lem:dressing} gives the diagonal OPDM of
$\Psi_\theta$ and zero pairing. For $\Xi$: each $\chi_x$ has definite particle number, so every two-point function
between different sites and every pairing function vanishes. Within a site, the components of $\chi_x$ are labelled by
$\Ok$ and carry $\Ok$ twice, as the system configuration and as the record (pair $a$ holds its fermion in
$b_{(x,a),2}$ if and only if $a\in\Ok$). A bilinear $c_a^\dagger c_b$ ($a\ne b$), $b_{a,1}^\dagger b_{a,2}$,
$c_a^\dagger b_{a',\alpha}$ or its adjoint maps a component to a vector whose configuration and record disagree,
orthogonal to every component. Diagonal elements: $\langle n_a\rangle=\sum_{\Ok\ni a}p(\Ok)=n_{x,a}$ and
$\langle b_{a,2}^\dagger b_{a,2}\rangle=n_{x,a}=1-\langle b_{a,1}^\dagger b_{a,1}\rangle$. The distribution $p_x$
exists because the vectors $(n_a)$ with $0\le n_a\le1$ and $\sum_an_a=m$ form the hypersimplex, the convex hull of the
indicator vectors of the $m$-subsets. The gap: each orbital contributes the eigenvalues $n_j$, $1-n_j$, $n_j$, whose
distances from $1/2$ are all $|n_j-\frac12|$. (b) as in the text. (c) Lemma~\ref{lem:hall} for $\Psi_\theta$; $\Xi$ is
the unique ground state of $-\sum_x|\chi_x\rangle\langle\chi_x|$, which is on-site and conserves each site charge, and
whose twisted family is constant, so its many-body Chern number is $0$; in infinite volume $Q_x$ does not excite $\Xi$,
so $\mathcal K=0$ is an admissible current and the Kapustin--Sopenko conductance is $0$. \qed

\paragraph{Theorem~\ref{thm:twoband}.} By Lemma~\ref{lem:dressing} the real-space system block is
$\lambda^2\rho+(1-\lambda^2)\diag\rho$; $\rho_{(x,a),(y,b)}$ is the Fourier coefficient of $P_{ab}(k)$, so $\diag\rho$ is
$\diag(n_A,n_B)=\frac12(1-\mb\sigma_z)$ on every site, and $\rho_\theta(k)=\frac12(1-g(k)\cdot\sigma)$. The ancilla
eigenvalues follow from Lemma~\ref{lem:dressing} with $4n_a(1-n_a)=1-\mb^2$ for both orbitals. (1) also uses
$|g|^2\le(\lambda^2+(1-\lambda^2)|\mb|)^2\le\lambda^2+(1-\lambda^2)\mb^2=r^2$, by convexity of the square. (2)
$|g|^2=\lambda^4+2\lambda^2(1-\lambda^2)\mb\,\dhat_z+(1-\lambda^2)^2\mb^2$ is minimized over $\dhat_z\in[-1,1]$ at
$\dhat_z=-\sgn(\mb)$ (for $\mb=0$ it equals $\lambda^4$); $g(k^*)=0$ with $\mb\ne0$ requires $\dhat(k^*)\parallel\zh$
with $\lambda^2\dhat_z(k^*)=-(1-\lambda^2)\mb$. The OPDM gap is $\min(\min_k|g|,r)=\min_k|g|$. (3) Above $\lc$,
$g_t=\lambda^2\dhat+t(1-\lambda^2)\mb\zh$, $t\in[0,1]$, has $|g_t|\ge\lambda^2-(1-\lambda^2)|\mb|>0$, so $\hat g$ is
homotopic to $\dhat$ and the two line bundles have the same Chern number. Below, $\sgn(\mb)g_z\ge(1-\lambda^2)|\mb|-
\lambda^2>0$ for all $k$, so $\hat g$ misses a pole and $g_t=t\lambda^2\dhat+(1-\lambda^2)\mb\zh$ contracts it. The
ancilla projector is $k$-independent and on-site. A map $T^2\to S^2$ of nonzero degree is onto, and then
$|\lambda^2-(1-\lambda^2)|\mb||=(1+|\mb|)|\lambda^2-\lc|$. (4) The same homotopies within the plane. If $d$ is
real-analytic, $g$ is analytic and, when $\Delta>0$, nonvanishing. Dephasing along another on-site axis $\hat u$ (gates
built from the occupations of rotated orbitals) gives the same statements with $\dhat_z\to\hat u\cdot\dhat$: conjugate
by the on-site one-particle unitary that rotates $\hat u$ to $\zh$. Proposition~\ref{prop:qwz}(1) uses Lemma~\ref{lem:hall}
at every $L\ge2$, where the twisted Bloch Hamiltonians are gapped because $|d|\ge1$ for QWZ at $M=1$; for $L=1$ the
hopping terms wrap onto one site. \qed

\paragraph{Remark~\ref{rem:connect}.} On such a family the flattened projectors form a continuous family of
projector-valued functions on $T^2$, whose Chern number is locally constant. The OPDM of a Gaussian state is its
projector. \qed

\section{Proof of Theorem~\ref{thm:bdi}}\label{app:bdi}

We write $\eta_{x,y,z}$ for the Pauli matrices in Nambu space, so that $S=\eta_x$ on every mode. (1) $K_j=n_j\Ht_j$ is
imaginary in the occupation basis, so $\T K_j\T^{-1}=-K_j$, and even; the rest is Lemma~\ref{lem:hall} without the
charge, and conjugation of the end operators by a product of on-site unitaries. (2) From $\gamma_{2j-1}=c_j+c_j^\dagger$,
$\gamma_{2j}=i(c_j-c_j^\dagger)$ one gets $-it_o\gamma_{2j-1}\gamma_{2j}=t_o(2n_j-1)$ and
$-it_e\gamma_{2j}\gamma_{2j+1}=-t_e(c_j^\dagger c_{j+1}+\mathrm{h.c.})+t_e(c_jc_{j+1}+\mathrm{h.c.})$, which is $\Hk$.
Its ground state has $\langle c_k^\dagger c_k\rangle=\frac12(1-\varepsilon_k/E_k)$ with
$\varepsilon_k=2t_o-2t_e\cos k$, $E_k^2=\varepsilon_k^2+4t_e^2\sin^2k$, and a real pairing function odd in $k$; in the
layout of Eq.~(1) of Ref.~\cite{HMBK2024} the Nambu matrix is $\frac12(1-e(k)\cdot\boldsymbol\eta)$ with
$e(k)=(0,\pm2t_e\sin k,\varepsilon_k)/E_k$, a unit vector in the $y$--$z$ plane that winds once when $|t_o|<|t_e|$.
$\bar z=\langle\varepsilon_k/E_k\rangle_{\rm BZ}$ has the sign of $t_o$: $\partial_{t_o}(\varepsilon_k/E_k)=8t_e^2\sin^2k/E_k^3>0$,
and $\bar z=0$ at $t_o=0$. Lemma~\ref{lem:dressing} in Nambu form gives the system block
$\frac12(1-g(k)\cdot\boldsymbol\eta)$, $g=\lambda^2e+(1-\lambda^2)\bar z\zh$, and on-site ancilla blocks. $\Psi_\theta$ is
real (real ground state, real gate, real $A_0$), so its Nambu matrix is real; with the built-in particle--hole structure
this is $S\varrho_\theta S=1-\varrho_\theta$ on every mode, and the flattened $\Pi$ inherits it. For a
translation-invariant $\Pi=\frac12(1-\hat g\cdot\boldsymbol\eta)$ on the infinite chain, $\Pi S\Pi=S(1-\Pi)\Pi=0$, so
$\Pi SX\Pi=\Pi S[X,\Pi]$; $[X,\Pi]$ acts as $i\partial_k\Pi$ in momentum space, and
$\nu=-2i\int\frac{dk}{2\pi}\tr[\Pi S\partial_k\Pi]=\pm\int\frac{dk}{2\pi}(\hat g_z\partial_k\hat g_y-\hat g_y\partial_k\hat g_z)$,
the winding of $\hat g$ in the $y$--$z$ plane, with the sign fixed by the Fourier convention. On the on-site ancilla
blocks $\Pi SX\Pi=X\Pi S\Pi=0$. Theorem~\ref{thm:twoband}(2) and (4) with $(\dhat,\mb)\to(e,\bar z)$ finish the proof,
because $e(0)$ and $e(\pi)$ are the two poles $\sgn(t_o\mp t_e)\zh$, so $-\sgn(\bar z)\zh$ is attained exactly when $e$
winds, and the gap formula is then an equality. (3) Appendix~\ref{app:numerics}. (4) For $|t_o|>|t_e|$, $e_z$ has the
sign of $t_o$ everywhere, so $\sgn(\bar z)g_z>0$ for every $\lambda$. \qed

\section{Certificates, numerics, code and the dephasing literature}\label{app:numerics}

Every number in this paper is printed by a script of the companion archive \cite{PeiCode}; Table~\ref{tab:code} lists
them. All scripts run in seconds on a laptop.

\begin{table}[h]
\centering
\caption{Scripts of the companion archive \cite{PeiCode} and the statements they support. ``Interval'' means
outward-rounded interval arithmetic; ``float'' means double precision.}
\label{tab:code}
\footnotesize
\begin{tabular}{@{}l l l@{}}
\hline
Script & Supports & Arithmetic\\
\hline
\texttt{fock\_dressing\_check.py} & Lemma~\ref{lem:dressing} & float, full Fock space\\
\texttt{fock\_product\_state\_check.py} & Theorem~\ref{thm:product}(a) & float, full Fock space\\
\texttt{qwz\_certificate.py A} & Proposition~\ref{prop:qwz}(2); $\gamma_{\rm d}^c$ interval (App.~\ref{app:numerics}) & interval\\
\texttt{qwz\_certificate.py B} & Proposition~\ref{prop:qwz}(3) & interval\\
\texttt{kitaev\_chain.py A} & Theorem~\ref{thm:bdi}(3) & interval\\
\texttt{kitaev\_chain.py B} & Theorem~\ref{thm:bdi}(3), $\nu_0=+1$; Fig.~\ref{fig:switch}(b) & float\\
\texttt{qwz\_flake\_marker.py} & open-flake marker (App.~\ref{app:numerics}) & float\\
\texttt{float\_values.py} & decay length; Corollary~\ref{cor:both}; $\gamma_{\rm d}^c=0.918365$ & float\\
\texttt{fig1\_data.py}, \texttt{fig1.tex} & Fig.~\ref{fig:switch} & float\\
\hline
\end{tabular}
\end{table}

\paragraph{Interval certificates.} \texttt{qwz\_certificate.py} encloses $\mb$ for QWZ at $M=1$ and $M=3/2$ by
$200\times200$ boxes of $[0,\pi]^2$ (the integrand $d_z/|d|$ is even in $k_x$ and in $k_y$), certifying $|d|^2>0$ on
every box, in \texttt{mpmath.iv} at 40 digits with outward rounding. The enclosure of $\lc=\mb/(1+\mb)$ is the image
of the endpoints, since the map is increasing; the side of the threshold at each rational $\lambda^2$ is decided
separately by the sign of $(1-\lambda^2)\mb-\lambda^2$, so the statement for $\lambda^2=8/25$ (margin in $[0.0065,0.0215]$)
does not rely on the printed $\lc$ interval. On the tori it encloses $\mb_L$, the gap $\min_k|g(k)|$, $\min_kg_z$ and
the FHS number $\frac1{2\pi}\sum_k\arg\tr[\Pi_k\Pi_{k+\hat x}\Pi_{k+\hat x+\hat y}\Pi_{k+\hat y}]$, each argument
enclosed away from the branch cut (monotone $\arctan$ evaluated at 60 digits at the endpoints and widened by
$10^{-45}$), and accepts an integer only if the enclosure of the sum lies within $1/4$ of it. On the $24\times24$ torus
at $\lambda^2=1/10$ the gap is $0.34205\ldots$, attained at $k=(\pi,\pi)$, and every plaquette phase is below $0.0028$
in modulus. \texttt{kitaev\_chain.py} encloses $\bar z$ for $t_o=1/2$, $t_e=1$ by $4000$ subintervals of $[0,\pi]$ and
decides the side of the threshold by the same sign test; a 30-digit closed form through complete elliptic integrals,
$\bar z=0.25865790\ldots$, is printed as a cross-check. These certify Proposition~\ref{prop:qwz}(2),(3) and
Theorem~\ref{thm:bdi}(3) apart from $\nu_0=+1$; the continuum statements are Theorems~\ref{thm:twoband} and~\ref{thm:bdi}.

\paragraph{Floating-point checks.} \texttt{fock\_dressing\_check.py} builds the full Fock space ($2^{12}$ and $2^{15}$
states) for random states of four and five orbitals (charge-conserving, parity-even without charge, real parity-even
with the imaginary hop, arbitrary), applies the gates with random angles in both orders, and compares every normal and
anomalous two-point function with Lemma~\ref{lem:dressing}: worst deviation $4.4\times10^{-16}$.
\texttt{fock\_product\_state\_check.py} does the same for Theorem~\ref{thm:product} on an interacting two-cell,
two-orbital ring: the OPDMs of $\Psi_\theta$ and $\Xi$ agree to $8.9\times10^{-16}$ on all $12$ modes, while the states
have overlap $0.70$ and different density correlations. \texttt{kitaev\_chain.py} evaluates Eq.~(2) of
Ref.~\cite{HMBK2024} on a ring of $120$ sites with antiperiodic boundary conditions, all $360$ modes in the Nambu layout
of its Eq.~(1), averaged over $20$ sites opposite the seam: $+1.000000$ at $\lambda^2=1$ and $1/2$ and $0.000000$ at
$\lambda^2=1/10$, with the chiral constraint satisfied to $2\times10^{-15}$; the trivial chain $t_o=1$, $t_e=1/2$ gives
$0.000000$ throughout. \texttt{qwz\_flake\_marker.py} evaluates the Bianco--Resta marker of the dressed QWZ state on an
open $16\times16$ flake with all $1536$ modes: $0.000000$ at the centre at $\lambda^2=1/10$, against modulus above
$0.9999$ at $\lambda^2=1$. \texttt{float\_values.py} gives the decay length of the flattened OPDM at $\lambda^2=1/10$,
about $1.3$ lattice spacings as for the undressed state; $\mb(M)$ on $[1,3]$; the values of
Corollary~\ref{cor:both}(3), $2\min_k|d|=0.030868$ and $2\max_k|d|=7.9$; and a check of Corollary~\ref{cor:both}(1) at
$M=1$ (OPDM gap $0.491169$, Chern number of the flattened projector $-1$ on all eight modes per cell, minimal gap $1$
along the path).

\paragraph{Comparison with Kiely and Xu.} Ref.~\cite{KielyXu2025} dephases by the site density with strength $\gamma_{\rm d}$ (its
$g$); its correlation matrix obeys $\partial_{\gamma_{\rm d}}\rho_{xy}=-(1-\delta_{xy})\rho_{xy}$ for sites $x,y$ (its Eq.~(2)), and the momentum-space form (its
Eq.~(4)) is solved by $e^{-\gamma_{\rm d}}\rho(k)+(1-e^{-\gamma_{\rm d}})\int\rho$. For QWZ, whose on-site interorbital coherence vanishes, this
is the system block of Lemma~\ref{lem:dressing} with $\lambda^2=e^{-\gamma_{\rm d}}$, although the mixed states differ (site
versus per-orbital dephasing), and in general the correlation matrices differ too. Their transition, where the
$\sigma_z$ coefficient at the Dirac momentum changes sign, is then the threshold of Theorem~\ref{thm:twoband},
$\gamma_{\rm d}^c=\ln(1+1/|\mb|)$: at $M=\gamma=3/2$, $\gamma_{\rm d}^c\in[0.9092,0.9276]$ (floating point $0.918365$), against their
$g_c\approx0.918$; it stays finite as $\gamma\to2$ and diverges as $\gamma\to0$, as they find. They liken the index
transition to earlier index changes in interacting systems (p.~3) and caution that correlation-matrix indices need not
agree with other definitions (p.~5). Huang \emph{et al.}\ \cite{Huang2026} find, for a Hofstadter Chern insulator under
flagged fermion-number dephasing, no mixed-state transition for $p<1$ and a canonical purification with spin-Hall Chern
number $-1$ for $0.1\le p\le0.9$. Reddy V \emph{et al.}\ \cite{Reddy2026} note that their auxiliary conductance does not
establish a physical conductance under dephasing.

\paragraph{Other diagnostics.} The many-body entanglement spectrum \cite{LiHaldane2008,Pollmann2010} of $\Psi_\theta$
on any region made of whole sites equals that of $\Psi\otimes A_0$, because $U_\theta$ is a product of on-site
unitaries; the single-particle entanglement spectrum \cite{Peschel2003,Fidkowski2010,TZV2010} is a restriction of the
OPDM and is subject to the same dressing. Zero-frequency Green's-function invariants \cite{WangZhang2012} can change
without a phase transition \cite{Gurarie2011,You2014}; the companion paper \cite{PeiII} shows this for windings of the
elementary field under symmetric dressings through a transfer identity (correlations of dressed fields in a state equal
those of elementary fields in the dressed state), which here holds at equal times: in $\Psi_\theta$ the OPDM of the
dressed fields $U_\theta c_jU_\theta^\dagger$ is the undressed one. Zheng \emph{et al.}\ \cite{Zheng2020} extract the
Chern number of an interacting Haldane--Hubbard model from the single-particle density matrix under a quasiparticle
condition, and Watanabe \cite{Watanabe2026} shows that finite sets of local density correlators do not in general
determine a many-body Berry phase.


\begin{thebibliography}{99}

\bibitem{BiancoResta2011} R. Bianco and R. Resta, \emph{Mapping topological order in coordinate space}, Phys.\ Rev.\ B
\textbf{84}, 241106 (2011), \href{https://doi.org/10.1103/PhysRevB.84.241106}{doi:10.1103/PhysRevB.84.241106}.

\bibitem{Hannukainen2022} J. D. Hannukainen, M. F. Mart\'inez, J. H. Bardarson, and T. Klein Kvorning, \emph{Local
topological markers in odd spatial dimensions and their application to amorphous topological matter}, Phys.\ Rev.\
Lett.\ \textbf{129}, 277601 (2022),
\href{https://doi.org/10.1103/PhysRevLett.129.277601}{doi:10.1103/PhysRevLett.129.277601}.

\bibitem{HMBK2024} J. D. Hannukainen, M. F. Mart\'inez, J. H. Bardarson, and T. Klein Kvorning, \emph{Interacting
local topological markers: A one-particle density matrix approach for characterizing the topology of interacting and
disordered states}, Phys.\ Rev.\ Research \textbf{6}, L032045 (2024),
\href{https://doi.org/10.1103/PhysRevResearch.6.L032045}{doi:10.1103/PhysRevResearch.6.L032045},
\href{https://arxiv.org/abs/2307.06447}{arXiv:2307.06447}.

\bibitem{Martinez2026} M. F. Mart\'inez, L. Jezequel, J. H. Bardarson, T. Klein Kvorning, and J. D. Hannukainen,
\emph{One-particle density matrix framework for mode-shell correspondence: Characterizing topology in amorphous
higher-order topological insulators}, Phys.\ Rev.\ Research \textbf{8}, 023320 (2026),
\href{https://doi.org/10.1103/rt48-gpfm}{doi:10.1103/rt48-gpfm}; locators refer to
\href{https://arxiv.org/abs/2509.03632v3}{arXiv:2509.03632v3}.

\bibitem{HannukainenCooper2025} J. D. Hannukainen and N. R. Cooper, \emph{Characterizing topology at nonzero
temperature: Topological invariants and indicators in the extended SSH model},
\href{https://arxiv.org/abs/2512.00464v2}{arXiv:2512.00464v2} (2026).

\bibitem{KleinKvorning2026} T. Klein Kvorning, M. F. Mart\'inez, and J. D. Hannukainen, \emph{Local
time-reversal-invariant topological markers in two dimensions},
\href{https://arxiv.org/abs/2609.28213v1}{arXiv:2609.28213v1} (2026).

\bibitem{FidkowskiKitaev2010} L. Fidkowski and A. Kitaev, \emph{Effects of interactions on the topological
classification of free fermion systems}, Phys.\ Rev.\ B \textbf{81}, 134509 (2010),
\href{https://doi.org/10.1103/PhysRevB.81.134509}{doi:10.1103/PhysRevB.81.134509}.

\bibitem{QWZ2006} X.-L. Qi, Y.-S. Wu, and S.-C. Zhang, \emph{Topological quantization of the spin Hall effect in
two-dimensional paramagnetic semiconductors}, Phys.\ Rev.\ B \textbf{74}, 085308 (2006),
\href{https://doi.org/10.1103/PhysRevB.74.085308}{doi:10.1103/PhysRevB.74.085308}.

\bibitem{KielyXu2025} T. G. Kiely and C. Xu, \emph{Phase transition of topological index driven by dephasing}, Phys.\
Rev.\ B \textbf{112}, L201112 (2025), \href{https://doi.org/10.1103/8vtp-khnq}{doi:10.1103/8vtp-khnq},
\href{https://arxiv.org/abs/2506.04102}{arXiv:2506.04102}.

\bibitem{TZV2010} A. M. Turner, Y. Zhang, and A. Vishwanath, \emph{Entanglement and inversion symmetry in topological
insulators}, Phys.\ Rev.\ B \textbf{82}, 241102 (2010),
\href{https://doi.org/10.1103/PhysRevB.82.241102}{doi:10.1103/PhysRevB.82.241102}.

\bibitem{Huang2026} X. Huang, S. Sang, C. Wang, and Y. Zou, \emph{Lifting the mixed to the pure: quantum phases of
matter from canonical purification}, \href{https://arxiv.org/abs/2610.41926}{arXiv:2610.41926} (2026).

\bibitem{Reddy2026} R. Reddy V, A. Dubey, P. Sarathi, and A. Das, \emph{Local correlations determine the dephasing
threshold of $\mathbb Z_2$ topology}, \href{https://arxiv.org/abs/2611.09668}{arXiv:2611.09668} (2026).

\bibitem{LiHaldane2008} H. Li and F. D. M. Haldane, \emph{Entanglement spectrum as a generalization of entanglement
entropy: Identification of topological order in non-Abelian fractional quantum Hall effect states}, Phys.\ Rev.\ Lett.\
\textbf{101}, 010504 (2008), \href{https://doi.org/10.1103/PhysRevLett.101.010504}{doi:10.1103/PhysRevLett.101.010504}.

\bibitem{Pollmann2010} F. Pollmann, A. M. Turner, E. Berg, and M. Oshikawa, \emph{Entanglement spectrum of a topological
phase in one dimension}, Phys.\ Rev.\ B \textbf{81}, 064439 (2010),
\href{https://doi.org/10.1103/PhysRevB.81.064439}{doi:10.1103/PhysRevB.81.064439}.

\bibitem{Peschel2003} I. Peschel, \emph{Calculation of reduced density matrices from correlation functions}, J.\ Phys.\
A: Math.\ Gen.\ \textbf{36}, L205 (2003),
\href{https://doi.org/10.1088/0305-4470/36/14/101}{doi:10.1088/0305-4470/36/14/101}.

\bibitem{Fidkowski2010} L. Fidkowski, \emph{Entanglement spectrum of topological insulators and superconductors},
Phys.\ Rev.\ Lett.\ \textbf{104}, 130502 (2010),
\href{https://doi.org/10.1103/PhysRevLett.104.130502}{doi:10.1103/PhysRevLett.104.130502}.

\bibitem{WangZhang2012} Z. Wang and S.-C. Zhang, \emph{Simplified topological invariants for interacting insulators},
Phys.\ Rev.\ X \textbf{2}, 031008 (2012), \href{https://doi.org/10.1103/PhysRevX.2.031008}{doi:10.1103/PhysRevX.2.031008}.

\bibitem{Gurarie2011} V. Gurarie, \emph{Single-particle Green's functions and interacting topological insulators},
Phys.\ Rev.\ B \textbf{83}, 085426 (2011),
\href{https://doi.org/10.1103/PhysRevB.83.085426}{doi:10.1103/PhysRevB.83.085426}.

\bibitem{You2014} Y.-Z. You, Z. Wang, J. Oon, and C. Xu, \emph{Topological number and fermion Green's function for
strongly interacting topological superconductors}, Phys.\ Rev.\ B \textbf{90}, 060502 (2014),
\href{https://doi.org/10.1103/PhysRevB.90.060502}{doi:10.1103/PhysRevB.90.060502}.

\bibitem{PeiII} Y. R. Pei, \emph{Green's-function windings are not phase invariants in interacting fermion chains},
preprint, Zenodo (2026), \href{https://doi.org/10.5281/zenodo.24042558}{doi:10.5281/zenodo.24042558}.

\bibitem{Zheng2020} J.-H. Zheng, B. Irsigler, L. Jiang, C. Weitenberg, and W. Hofstetter, \emph{Measuring an
interaction-induced topological phase transition via the single-particle density matrix}, Phys.\ Rev.\ A
\textbf{101}, 013631 (2020), \href{https://doi.org/10.1103/PhysRevA.101.013631}{doi:10.1103/PhysRevA.101.013631},
\href{https://arxiv.org/abs/1812.01991}{arXiv:1812.01991}.

\bibitem{Watanabe2026} K. Watanabe, \emph{Information hierarchy in many-body Berry phase},
\href{https://arxiv.org/abs/2606.02155}{arXiv:2606.02155} (2026).

\bibitem{ChenGuWen2010} X. Chen, Z.-C. Gu, and X.-G. Wen, \emph{Local unitary transformation, long-range quantum
entanglement, wave function renormalization, and topological order}, Phys.\ Rev.\ B \textbf{82}, 155138 (2010),
\href{https://doi.org/10.1103/PhysRevB.82.155138}{doi:10.1103/PhysRevB.82.155138}.

\bibitem{HastingsWen2005} M. B. Hastings and X.-G. Wen, \emph{Quasiadiabatic continuation of quantum states: The
stability of topological ground-state degeneracy and emergent gauge invariance}, Phys.\ Rev.\ B \textbf{72}, 045141
(2005), \href{https://doi.org/10.1103/PhysRevB.72.045141}{doi:10.1103/PhysRevB.72.045141}.

\bibitem{Bachmann2012} S. Bachmann, S. Michalakis, B. Nachtergaele, and R. Sims, \emph{Automorphic equivalence within
gapped phases of quantum lattice systems}, Commun.\ Math.\ Phys.\ \textbf{309}, 835 (2012),
\href{https://doi.org/10.1007/s00220-011-1380-0}{doi:10.1007/s00220-011-1380-0}.

\bibitem{NTW1985} Q. Niu, D. J. Thouless, and Y.-S. Wu, \emph{Quantized Hall conductance as a topological invariant},
Phys.\ Rev.\ B \textbf{31}, 3372 (1985), \href{https://doi.org/10.1103/PhysRevB.31.3372}{doi:10.1103/PhysRevB.31.3372}.

\bibitem{KapustinSopenko2020} A. Kapustin and N. Sopenko, \emph{Hall conductance and the statistics of flux insertions
in gapped interacting lattice systems}, J.\ Math.\ Phys.\ \textbf{61}, 101901 (2020),
\href{https://doi.org/10.1063/5.0022944}{doi:10.1063/5.0022944}, \href{https://arxiv.org/abs/2006.14151}{arXiv:2006.14151}.

\bibitem{FHS2005} T. Fukui, Y. Hatsugai, and H. Suzuki, \emph{Chern numbers in discretized Brillouin zone: Efficient
method of computing (spin) Hall conductances}, J.\ Phys.\ Soc.\ Jpn.\ \textbf{74}, 1674 (2005),
\href{https://doi.org/10.1143/JPSJ.74.1674}{doi:10.1143/JPSJ.74.1674}.

\bibitem{Kitaev2001} A. Yu. Kitaev, \emph{Unpaired Majorana fermions in quantum wires}, Phys.-Usp.\ \textbf{44}, 131
(2001), \href{https://doi.org/10.1070/1063-7869/44/10S/S29}{doi:10.1070/1063-7869/44/10S/S29}.

\bibitem{FidkowskiKitaev2011} L. Fidkowski and A. Kitaev, \emph{Topological phases of fermions in one dimension},
Phys.\ Rev.\ B \textbf{83}, 075103 (2011),
\href{https://doi.org/10.1103/PhysRevB.83.075103}{doi:10.1103/PhysRevB.83.075103}.

\bibitem{TurnerPollmannBerg2011} A. M. Turner, F. Pollmann, and E. Berg, \emph{Topological phases of one-dimensional
fermions: An entanglement point of view}, Phys.\ Rev.\ B \textbf{83}, 075102 (2011),
\href{https://doi.org/10.1103/PhysRevB.83.075102}{doi:10.1103/PhysRevB.83.075102}.

\bibitem{Kitaev2006} A. Kitaev, \emph{Anyons in an exactly solved model and beyond}, Ann.\ Phys.\ \textbf{321}, 2
(2006), \href{https://doi.org/10.1016/j.aop.2005.10.005}{doi:10.1016/j.aop.2005.10.005}.

\bibitem{PeiCode} Y. R. Pei, \emph{Companion code and data for: A gapped one-particle density matrix does not
determine the topological phase}, Zenodo (2026), \href{https://doi.org/\CodeDOI}{doi:\CodeDOI}.

\end{thebibliography}
\end{document}